\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.07in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,70,92}
\usepackage[hidelinks]{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={One-parameter faithful monodromy on the punctured Gaussian lattice},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\OO}{\mathcal O}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\fall}{\mathcal F}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\adj}{adj}
\allowdisplaybreaks[1]
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the thirty-first paper in the series \emph{Complex Geometry of Integers}.}
\title[One-parameter monodromy on the Gaussian lattice]{One-parameter faithful monodromy on the punctured Gaussian lattice}
\begin{document}
\begin{abstract}
We study a rank-two system on the complement of the Gaussian integers.
Its upper entry is a fixed logarithmic differential built from divisor
counts. The lower entry is a constant multiple of $\mathrm{d}(x^4)$.
Outside an at most countable set of parameters, the monodromy is faithful.
For each nontrivial nonperipheral class, a shortest closed geodesic or
polygon in a flat metric determines the exponential growth rate of the
trace in all but finitely many directions in the square-root parameter.
The proof controls escape to infinity and retains every turn at a
simple pole. For any fixed finite list of based loops, the exact Taylor
coefficients at zero of four trace functions through order
$O(n^{5/3})$ distinguish all based classes represented by words of length at most $n$ in these loops and their inverses.
\end{abstract}
\maketitle

\section{One scalar parameter}

A meridian around a simple pole in the system below has nonidentity
unipotent transport for every value of the parameter. At parameter zero
all these matrices commute. A single scalar perturbation of the other
entry suffices to distinguish all based loops up to homotopy, even
with infinitely many punctures. We also bound the number of Taylor
coefficients needed to make this distinction on a finite set of words.

\subsection{The differential}
Put $\OO=\Z[\ii]$, $\mathcal E=\{1,-1,\ii,-\ii\}$, and
\[
 X=\C\setminus\OO,\qquad S=\{a^4:a\in\OO\},\qquad
 Y=\C\setminus S,\qquad \pi(x)=x^4=s .
\]
For nonzero $a\in\OO$, let $g(a)$ count the ideals $J$ with
$(a)\subsetneq J\subsetneq\OO$, and let $r(a)$ count those of the
form $d\OO$ with an integer $d\ge2$. Set $g(0)=r(0)=0$ and $w=g+r$.
For each $a\in\OO$ define
\[
 \nu_a=w(a)+\sum_{\epsilon\in\mathcal E} w(a-12\epsilon).
\]
These weights are constant on unit orbits $[a]$. Define
\begin{equation}\label{eq:q}
 q(s)=\frac{\nu_0}{4s}
       +\sum_{[a]\ne[0]}\frac{\nu_a}{s-a^4},
 \qquad  D(x)=4x^3q(x^4).
\end{equation}
Section~\ref{sec:metric} proves convergence and shows that every
pole has a positive residue. In particular the residues of $q$ at
$0,1$ are $12,6$, respectively.

With $E=E_{12}$ and $F=E_{21}$ in matrix-unit notation, consider
\begin{equation}\label{eq:system}
 \dd V=\left(\frac{q(s)}{2\pi\ii}E+tF\right)V\,\dd s,
 \qquad t\in\C .
\end{equation}
On $X$ we use its pullback, whose two off-diagonal entries are
$D(x)\dd x/(2\pi\ii)$ and $t\,\dd(x^4)$. Fix compatible base points
in $X$ and $Y$. For traversal of $a$ followed by $b$, the transport
matrices satisfy $T_{ab}=T_b T_a$ and have determinant one.
The representation is $\gamma\mapsto T_\gamma^{-1}$.
A peripheral class is a conjugate of a nonzero power of a single
meridian. We call all classes other than the identity and the
peripheral classes \emph{essential}. Put
\[
 f_\gamma(t)=\tr T_\gamma(t)-2 .
\]

\begin{theorem}\label{th:faith}
For every essential class on either surface, $f_\gamma$ is a nonzero
entire function. Outside a countable subset of $\C$, the representations
on both surfaces are faithful and trace two occurs precisely for the
identity and peripheral classes.
\end{theorem}

For the second result choose two based positive meridians $A,B$ about
$0,1$ on the surface under consideration. For a based class $v$ let
\begin{equation}\label{eq:read}
 \mathcal R_v(t)=\big(\tr T_{vR}(t)\big)_{R=1,A,B,AB}.
\end{equation}
All four traces are invariant under a common change of frame.

\begin{theorem}\label{th:jets}
Fix a finite list of based loops on either surface. For each $n\ge1$
and every essential word $v$ of length at most $n$ in the list and
its inverses, there is $\lambda_v\in\C$ with
\[
 |\lambda_v|\le C n^{2/3},\qquad
 |f_v(2\pi\ii\lambda_v^2)|>1,\qquad
 \ord_{t=0} f_v\le C n^{5/3}.
\]
The Taylor coefficients of \eqref{eq:read} through degree
$\lceil C n^{5/3}\rceil$ distinguish all distinct based classes
represented by words in the list and its inverses of length at most $n$, including peripheral
words and the identity. The constant may depend on the list and the
reference loops.
\end{theorem}

The parameter witnessing growth can depend on the word.
The Taylor data in Theorem~\ref{th:jets} are taken at a single,
fixed point. The bound concerns exact coefficients. We make no claim
of optimality of the exponent for general finite lists.

\subsection{Context and method}
The preceding paper on Gaussian monodromy \cite{CGI} allows an
arbitrary entire lower differential $\dd h(s)$ and obtains faithfulness
for a random choice of $h$. Such a result leaves open the restriction
$h(s)=ts$. We use the same divisor differential and four reference
loops. All arguments needed for this restriction are given here.

Dumas \cite{Dumas} related holonomy limits on compact surfaces to the
flat geometry of quadratic differentials. The sector solutions and
connection matrices in Cao and Tan \cite[\S4]{CT} are closely related
to the local analysis below. In the present problem the metric has
infinitely many finite-distance punctures. We prove an arithmetic
estimate at infinity, pass through each puncture with its prescribed
number of turns, and allow the directions of the segments to depend
on word length. Masur's quadratic counting bound on a compact auxiliary
surface then gives the exponent in Theorem~\ref{th:jets}.

\section{The flat metric at infinity}\label{sec:metric}

A proper nonunit divisor of $a$ or its complementary divisor has
modulus at most $\sqrt{|a|}$. Counting these lattice points gives
$g(a)=O(|a|)$ and $r\le g$. Thus \eqref{eq:q} converges normally
off $S$. In each of the two fields modulo $2+\ii$ and $2-\ii$ the
five offsets $0,\pm12,\pm12\ii$ exhaust the residues. If all five
$g$-values were at most one, each of the two positions divisible by
the respective prime would be zero or associated to that prime or
its square. Both positions would have modulus at most five. Distinct
positions are at least twelve apart. A common nonzero position has
two distinct prime factors and hence $g\ge2$. A common zero position
puts an associate of $12$ in the list, again giving $g\ge2$.
Consequently $\nu_a\ge2$. The factorization
$12\sim (1+\ii)^4\,3$ gives $g(12)=8$, $r(12)=4$ and $\nu_0=48$.
At $1$ the two real translates are associated to $11$ and $13$,
with weights $0$ and $2$. The other two have norm $145=5\cdot29$,
each of weight $2$.

For comparison with the separate divisor kernels put
$B(v)=\sum_{[a]\ne[0]}4w(a)v^3/(v^4-a^4)$. Then
\[
 D(x)=B(x)+\sum_{\epsilon\in\mathcal E}\epsilon B(\epsilon x-12).
\]
Indeed, truncate $B$ to complete orbits in a disk. The resulting
rational sum vanishes at infinity and its residues, constant on
orbits, are the truncated five-term sums. Recombining those orbits
and using the summable majorant from $w(a)=O(|a|)$ proves the identity.

\begin{lemma}\label{lem:avg}
For any compactly supported Lipschitz function $\phi$ on $\C$,
\begin{equation}\label{eq:average}
 \sum_{a\in\OO}\nu_a\phi(a/R)
 =\frac{5\pi}{2}R^2\log R\int_{\C}\phi\,\dd A+O_\phi(R^2),
\end{equation}
where $\dd A$ is Euclidean area. For $|x|=R\ge20$ and $0<h\le R$,
\[
 \sum_{|a-x|\le h}\nu_a\ll h^2\log R+R .
\]
\end{lemma}
\begin{proof}
For the $g$-sum write $a=de$ with both factors nonunits, $d$
running through representatives modulo units and $e$ through all
nonzero elements. Take $C$ with $\supp\phi\subseteq\{|z|\le C\}$
and put $U=\sqrt{CR}$. At least one factor has modulus at most
$U$. The two small-factor sums are equal by exchanging the ideal
factors, with at most $O_\phi(U^4)$ double counting. For fixed
$|d|\le U$, integration over translated, rotated squares gives
\[
 \sum_e\phi(de/R)
 =R^2|d|^{-2}\int\phi\,\dd A+O_\phi(R/|d|+1).
\]
Indeed the oscillation on a square is $O_\phi(|d|/R)$, and deleting
zero and the units costs $O_\phi(1)$. The errors sum to
$O_\phi(RU+U^2)$. The number of nonzero orbits of modulus at most $u$
is $\pi u^2/4+O(u+1)$, so partial summation gives
$\sum_{0<|d|\le U}^{\rm orbits}|d|^{-2}=(\pi/2)\log U+O(1)$.
The two small-factor sums give the coefficient $\pi/2$ of
$R^2\log R$. The $r$-sum is $O_\phi(R^2)$ by summing $O_C(R^2/d^2)$
over integers $2\le d\le CR$. The five bounded shifts preserve the
main term, with uniform errors for bounded supports and Lipschitz norms.
For the local bound use the same split at $O(\sqrt R)$, counting
$O(1+h^2/|d|^2)$ lattice multiples per small factor.
\end{proof}

\begin{proposition}\label{prop:proper}
Uniformly for $|\zeta|=1$ and $\dist(R\zeta,\OO)\ge1/4$ one has
\[
 \frac{D(R\zeta)}{R\log R}=\frac{5\pi^2}{2\zeta}+o(1).
\]
The completion of $Y$ in the length element $|q|^{1/2}|\dd s|$
is proper and adds just the points of $S$.
\end{proposition}
\begin{proof}
Write $x=R\zeta$. In the sum of simple fractions for $D$, the
absolute contribution of $|a-x|\le\eps R$ is
$O(\eps R\log R+R)$ by summing the local bound divided by $h$
over dyadic radii down to $1/4$. For $|a|>MR$, $M>2$, group
the four fractions per orbit. A group contributes at most
$C\nu_a R^3/|a|^4$, so the tail is $O(R\log(MR)/M^2)$ by dyadic
summation. Between these ranges apply \eqref{eq:average} to the
kernel $(\zeta-v)^{-1}$ with smooth cutoffs at the two ends, radial
in $v$ at the outer end. The Lipschitz norms for fixed cutoffs are
uniform in $\zeta$. Taking the limit and then removing the cutoffs
gives the claimed value, since the circular mean of
$(\zeta-v)^{-1}$ is $1/\zeta$ for $|v|<1$ and zero for $|v|>1$.

The lifted length element is
$2|x|^{3/2}|D(x)|^{1/2}|\dd x|$, bounded below by
$c|x|^2\sqrt{\log |x|}\,|\dd x|$ far out and off the open lattice
disks of radius $1/4$. Crossing an annulus of width two requires
at least $1/2$ of Euclidean length outside these disks, by their
mutual separation and diameter. Thus the distance to large circles
tends to infinity, also downstairs by lifting. At a zero or pole
of order $m$ (a simple pole has $m=-1$), a primitive
$w=\int\sqrt q\,\dd s$ gives a Euclidean cone of angle $(m+2)\pi$.
In fact $w=(s-\beta)^{(m+2)/2}h_0(s)$ with $h_0(\beta)\ne0$
after centering $w$ at the vertex $\beta$. Each completed local
cone has the ordinary disk topology. The distance bound at infinity
now gives compactness of closed bounded sets.
\end{proof}

\section{Shortest representatives with marked turns}\label{sec:shortest}

Call the zeros and poles of $q$ vertices. Off the vertices the
coordinates $w$ above differ by $w\mapsto\pm w+c$. Lengths and
unoriented directions are therefore well defined. At a pole the
angular coordinate on a punctured cone takes values modulo $\pi$.
We keep a real lift of the turn from the outward ray of the incoming
edge to that of the outgoing edge.

\begin{lemma}\label{lem:polygon}
The infimum $\ell$ of lengths in an essential free homotopy class
on $Y$ is positive. It is represented in the completion by a regular
closed geodesic or by a cyclic sequence of straight segments of
positive length joining vertices. Both angles at a zero are at least
$\pi$. At a pole the absolute lifted turn is at least $\pi$.
Replacing the visits to poles by arbitrarily small circular detours
with the marked turns gives representatives of the original class.
\end{lemma}
\begin{proof}
Choose a round disk containing one representative and an extra
puncture with winding zero, with boundary disjoint from $S$.
Every representative meets the disk. Indeed, on filling the outside
punctures a loop outside becomes a power of the boundary. Its winding
at the extra puncture forces that power to be zero. The original
representative would then contract in the punctured disk by radial
retraction, a contradiction.

Take a constant-speed minimizing sequence on $\R/\Z$. By
Proposition~\ref{prop:proper} its images lie in one compact set and a
subsequence converges uniformly. Length tending to zero would put
the loops in a single ordinary or once-punctured disk. Thus
$\ell>0$. On any sufficiently small subinterval whose limiting
image lies in a regular coordinate disk, the flat chord has length
$\ell$ times the duration. A strict inequality would save a fixed
amount on the approximating loops, by continuity of the chord length.
The limit is $\ell$-Lipschitz and hence straight there with speed $\ell$.

Two sufficiently close visits to one vertex would trap the intervening
arc in a cone disk. The approximating arcs have endpoints tending to
the vertex. Replace each arc by radii and a circular arc preserving
its lifted turn at a puncture. The inner radius can be chosen separately
for each arc, making the cost tend to zero even for unbounded turns.
This saves a positive limiting length for the two fixed visit times,
which is impossible. The compact set has only finitely many vertices,
so there are finitely many visits.

Cut the limit just before and after each visit inside a cone disk.
The intervening straight portions can be joined to their approximations
by homotopies in finitely many regular charts, using short endpoint
links. At a zero either angle smaller than $\pi$ would permit a shorter
chord. At a pole any lift of the limiting turn of absolute value less
than $\pi$ likewise gives a shorter chord in the corresponding developed
sector. Only finitely many lifts violate the angle condition. After
including the endpoint links, none of these choices can occur along
a sufficiently late approximant. Use one such approximant to fix
all turn markings. The resulting polygon with small detours has
the required class and limiting length.
\end{proof}

\begin{lemma}\label{lem:window}
For classes represented by words in a fixed finite list, all the
essential classes admit polygons or closed geodesics as above in
one compact part of the completed surface.
\end{lemma}
\begin{proof}
Equip the universal cover of $Y$ with the lifted length metric and
denote its completion by $Z$. A Cauchy sequence projects to a
convergent sequence and eventually stays in one lifted small disk
or punctured disk. For this last assertion take two concentric
cone disks and use the positive distance between their boundaries.
The punctured disk about a pole injects on fundamental groups by
winding number. Each lift therefore completes to an infinite-angle
cone, the Euclidean cone on a line. The other cone angles are at
least $3\pi$.

The completed cover is simply connected. Subdivide a loop among small
contractible cone or ordinary neighborhoods. Move subdivision points
off the added vertices inside the overlaps and connect consecutive
points inside the neighborhoods avoiding the added vertices, which
is possible since each such punctured neighborhood is path connected.
The replacements are homotopic through the neighborhoods, and the new
loop contracts in the original universal cover. The links of vertices
are lines or circles of length at least $2\pi$. The cone criterion
and the Cartan--Hadamard theorem
\cite[Theorems II.3.14 and II.4.1]{BH} give that $Z$ is
$\mathrm{CAT}(0)$.
Lift the polygon using the markings and concatenate the translates
periodically. The angle tests give a local geodesic, hence a geodesic
line. This is an axis for the deck transformation of the word, after
conjugating the lift if needed.

Take a round disk containing the chosen loops and at least two
punctures, with regular boundary. Choose a lift of the base point to identify words with deck
transformations. Write $D_0$ for the closure in $Z$ of the lifted
component of the punctured interior containing this point.
Every word in the list stabilizes $D_0$. Each outside component
meets $D_0$ in its closure along a single lifted boundary line $b$.
Indeed the uncompleted universal cover is topologically a plane,
and each lifted boundary is a proper line, since the boundary
has infinite order and lifts form a locally finite collection.
The lifted interior is connected and lies on one side of each
boundary line. The other side contains no further boundary of this
interior, and these outer sides are disjoint. They exhaust the
exterior by taking a path to the interior up to its first boundary
contact. Completion preserves this separation because a neighborhood
of each added point misses the boundary and remains connected after
deleting its vertex.

The boundary class is essential. Its axis from Lemma~\ref{lem:polygon}
can be chosen for the generator stabilizing $b$. Pair one period
of $b$ continuously with one period of that axis and extend
equivariantly. The distances of paired points are bounded, uniformly
over all boundary lifts by deck transformations. If the word axis
lies wholly in one exterior component, its transformation stabilizes
$b$ and is a power of the boundary generator. Use the boundary
axis for this power. Otherwise every excursion has endpoints on
the same $b$, by periodicity and the separation just proved.
Convexity of the distance between proportionally parametrized
geodesics bounds the excursion by the same distance from the
boundary axis. Projection gives a fixed bounded neighborhood of
the disk and the projected boundary axis, with compact closure
by Proposition~\ref{prop:proper}.
\end{proof}

\section{Propagation through a vertex}\label{sec:transfer}

Along every fixed piecewise smooth path, iteration of the linear
integral equation in \eqref{eq:system} gives entire dependence on $t$
by locally uniform absolute convergence. At a pole $\beta$ let
$\rho_\beta$ be the residue of $q$. In $v=s-\beta$ the coefficient
is $L/v+A(v)$ with $L=\rho_\beta E/(2\pi\ii)$ and $A$ regular.
A fundamental matrix $P(v)v^L$ has $P(0)=I$ and
\[
 P_n=(nI-\ad L)^{-1}\sum_{j+k=n-1} A_jP_k,\qquad n\ge1 .
\]
The inverse has norm $O(1/n)$ since $(\ad L)^3=0$. The scalar
majorant $p'=C(\sum\|A_j\|v^j)p$, $p(0)=1$, gives convergence.
Thus the local transport is conjugate to $I+\rho_\beta E$ for
every $t$.

\subsection{Natural coordinates}
Set $t=2\pi\ii\lambda^2$ with $\lambda\ne0$.
The second component solves $y''=\lambda^2 qy$ in $s$.
Its state $(y,y')$ is obtained from the original column by an
invertible constant matrix. Write $U=y/\sqrt{s_w}$, where subscripts
denote derivatives, and use $u=\lambda w$, $R=|\lambda|$. Then
\begin{equation}\label{eq:schwarz}
 U_{uu}=(1+V_R)U,\qquad V_R=-\frac{\{s,w\}}{2\lambda^2},
 \qquad \{s,w\}=\frac{s_{www}}{s_w}
                  -\frac32\left(\frac{s_{ww}}{s_w}\right)^2 .
\end{equation}
At a vertex of order $m$ put $p=m+2$, $\alpha=1/p$. Locally
$s=h(w^{2/p})$ with $h$ regular and locally univalent. The Schwarzian
chain rule gives, on $1\le |u|\le rR$ in a small cone disk,
\begin{equation}\label{eq:pert}
 V_R(u)=\frac{\alpha^2-1/4}{u^2}
          +O(R^{-4/p}|u|^{-2+4/p}),\qquad |V_R|\le C|u|^{-2}.
\end{equation}
The integral of the error on a radial segment, together with that
on a bounded angular arc at radius one, is
\[
 O(\eta_p(R)),\qquad
 \eta_p(R)=R^{-4/p}\left(1+\int_1^{rR}v^{-2+4/p}\,\dd v\right)
 \longrightarrow0.
\]
In the state $(U,U_u)^{\mathsf T}$ a change of coordinate
$w\mapsto\pm w+c$ multiplies the column by a unit scalar and,
in the negative case, reverses the second coordinate. Put
$r_\sigma=(1,\sigma)^{\mathsf T}$ and $\ell_\sigma=(1,\sigma)/2$
for $\sigma=\pm1$.

\subsection{Sector solutions}
For each outward ray with $\Re u\ne0$ choose the integer $j$ with
$|\arg u-j\pi|<\pi/2$ using the lifted argument. Put
$\sigma=(-1)^j$. For the model obtained by retaining the inverse
square term in \eqref{eq:pert}, the decaying solution is
\[
 k_j(u)=\sqrt{2\ee^{-\ii j\pi}u/\pi}\,
          K_\alpha(\ee^{-\ii j\pi}u).
\]
Start with rotated argument in $(-\pi/2,\pi/2)$ and continue on
the logarithmic cover. With $W(a,b)=ab'-a'b$,
\begin{equation}\label{eq:wronskian}
 W(k_{j_1},k_{j_2})=
 2\ii\,\ee^{-\ii(j_1+j_2)\pi/2}
 \frac{\sin(\pi(j_2-j_1)\alpha)}{\sin(\pi\alpha)} .
\end{equation}
For nonintegral $\alpha$, take $A_\pm=\sqrt u I_{\pm\alpha}(u)$.
The modified Bessel identities \cite[\S\S10.27, 10.28, 10.34]{DLMF}
give $W(A_-,A_+)=2\sin(\pi\alpha)/\pi$ and
\[
 k_j=\frac{\sqrt{\pi/2}\,\ee^{-\ii j\pi/2}}{\sin(\pi\alpha)}
       \left(\ee^{\ii j\pi\alpha}A_-
             -\ee^{-\ii j\pi\alpha}A_+\right).
\]
This proves \eqref{eq:wronskian} by expansion. Continuity in the
order gives its value at $\alpha=1$.

\begin{lemma}\label{lem:ray}
Let $z$ lie on an outward ray at radius $rR$ in the $u$-plane.
Let $C_j$ transport the state of \eqref{eq:schwarz} from $z$
radially to radius one and then along a bounded lifted arc to
a common point $u_*$. With $v_j=(k_j(u_*),k_j'(u_*))^{\mathsf T}$,
\[
 \ee^{-\sigma z} C_j=v_j\ell_{-\sigma}
    +O\left(\eta_p(R)+R^{-1}+\ee^{-2|\Re z|}\right).
\]
The constants are uniform up to the sector boundaries for fixed
bounds on the arc lengths and a fixed finite set of vertices.
\end{lemma}
\begin{proof}
For a radial inward segment from $a$ to $b$ normalize the propagator
by $\exp(-\sigma(a-b))$. In the free eigenbasis $r_\pm$ the
normalized free propagator has norm at most one. These normalizations
multiply on adjacent segments. Variation of constants bounds the
normalized perturbed propagator by
$\exp(C\int |V_R(u)|\,|\dd u|)$ up to a fixed change of basis.
For the actual and model propagators $P_1,P_2$, both normalized,
the difference is
\[
 \int_a^b P_1(b,u)(V_1(u)-V_2(u))F P_2(u,a)\,\dd u.
\]
The bound in \eqref{eq:pert} makes both propagators uniformly
bounded. The difference costs $O(\eta_p(R))$. On the bounded arc
the same estimate holds without normalization and the remaining
exponential at radius one is bounded.

For the model choose the neighboring solution $k_{j\pm1}$ with
rotated argument at $z$ of absolute value at most $\pi$.
By the uniform large-argument expansions of $K_\alpha$ and its
derivative \cite[\S10.40]{DLMF}, the two state columns at $z$ are
\[
 \ee^{-\sigma z}(r_{-\sigma}+O(R^{-1})),\qquad
 \ee^{\sigma z}(r_\sigma+O(R^{-1})).
\]
After removing the exponentials the inverse has rows
$\ell_{-\sigma}+O(R^{-1})$ and $\ell_\sigma+O(R^{-1})$.
The inner endpoint columns are bounded by continuation over bounded
angles, with the argument lift initially chosen in a bounded range.
Multiplying by this inner matrix and normalizing proves the estimate.
\end{proof}

\subsection{The crossing coefficient}
Label the incoming and outgoing sides by $a,b$, using outward rays
for both. In the local state, the crossing matrix is $C_b^{-1} C_a$.
Each $C_j$ has determinant one. On two-by-two matrices the adjugate
is linear. Thus, writing $M=\min(|\Re z_a|,|\Re z_b|)$, we obtain
for bounded turns
\begin{align}
 \ee^{-\sigma_a z_a-\sigma_b z_b} C_b^{-1}C_a
 &=\kappa r_{\sigma_b}\ell_{-\sigma_a}
       +O(\eta_p(R)+R^{-1}+\ee^{-2M}),\label{eq:cross}\\
 \kappa&=\frac{\sigma_b}{2}W(k_{j_b},k_{j_a}).\notag
\end{align}
Indeed $\adj(v_b\ell_{-\sigma_b})v_a$ is
$\sigma_b W(k_{j_b},k_{j_a})r_{\sigma_b}/2$.
For $d=j_b-j_a$ the magnitude is
\begin{equation}\label{eq:amp}
 |\kappa|=
 \begin{cases}
 |\sin(\pi d/p)/\sin(\pi/p)|,&p>1,\\
 |d|,&p=1 .
 \end{cases}
\end{equation}
At a zero the two angle inequalities give $1\le|d|\le p-1$
upon taking a turn inside the cone. At a pole the lifted angle
has absolute value at least $\pi$, so $d\ne0$.
In each case $|\kappa|\ge1$.

\begin{lemma}\label{lem:turns}
At a simple pole the error in \eqref{eq:cross} divided by
$|\kappa|$ is uniformly $O(\eta_1(R)+R^{-1}+\ee^{-2M})$
for all turns with $d\ne0$.
\end{lemma}
\begin{proof}
Use a bounded representative of the turn and add $k\pi$ in the
flat coordinate, $k\in\Z$. Then $d=d_0+k$ with $d_0$ bounded.
The endpoint argument index changes by $k$ and $z_b,\sigma_b$
both acquire the factor $(-1)^k$. Thus the exponential in
\eqref{eq:cross} is unchanged.
In fixed endpoint frames the exact matrix is affine in $k$,
since each extra physical turn inserts a power of a conjugate of
$I+\rho_\beta E$. To compare the leading matrices in those frames,
use $s=h(w^2)$. The continued state at the outgoing endpoint
equals $\ii^{-k}\operatorname{diag}(1,(-1)^k)$ times the state
in the original branch, since $s_w=2wh'(w^2)$.
Undo this factor on the left in \eqref{eq:cross}.
The column direction is then fixed. In \eqref{eq:wronskian}
the limit of $\sin(\pi d\alpha)/\sin(\pi\alpha)$ at $\alpha=1$
is $(-1)^{d-1}d$. Its alternating sign cancels the change of
$\sigma_b$, and the factor $\ii^{-k}$ from the Wronskian
cancels the phase in the frame correction. Hence the leading
matrix is a fixed matrix times $d_0+k$, including the case of
a vanishing leading term for the bounded representative.
Subtracting the two affine expressions and using the absolute
estimates for $k=0,1$ costs at most $C(1+|k|)$ times the error
in \eqref{eq:cross}. For $d\ne0$, this is at most a constant
times $|d|$ times that error.
\end{proof}

\section{Directional growth and trace zeros}\label{sec:growth}

For an essential class $\gamma$ on $Y$ choose a shortest
representative from Lemma~\ref{lem:polygon}. Write $\Delta w_e$
for the developed displacements of its straight edges, up to sign.
A regular closed geodesic counts as a single edge developed along
one period. Set
\[
 H_\gamma(z)=\sum_e|\Re(z\Delta w_e)|,\qquad
 \fall_\gamma(\lambda)= f_\gamma(2\pi\ii\lambda^2).
\]

\begin{proposition}\label{prop:growth}
For every $\theta$ such that $\Re(\ee^{\ii\theta}\Delta w_e)\ne0$
for every edge,
\[
 \lim_{R\to\infty} R^{-1}\log|\fall_\gamma(R\ee^{\ii\theta})|
 =H_\gamma(\ee^{\ii\theta})>0 .
\]
\end{proposition}
\begin{proof}
Cut the polygon at small fixed radii at its vertices, taking
detours at radius $1/R$ in $w$ with the marked turns. At zeros
these detours preserve the class because zeros are included in $Y$.
For a fixed regular straight portion, choose
$\sigma=\operatorname{sign}\Re(\lambda\Delta w)$. As in
Lemma~\ref{lem:ray}, the propagator $P$ satisfies
\begin{equation}\label{eq:straight}
 \ee^{-\sigma\lambda\Delta w}P
 =r_\sigma\ell_\sigma+
 O\left(L\ee^{CL}+\ee^{-2|\Re(\lambda\Delta w)|}\right),
 \qquad
 L=\frac{1}{2R}\int|\{s,w\}|\,|\dd w|.
\end{equation}
Indeed the free propagator has the stated leading projector and
its other eigenvalue after normalization has modulus
$\ee^{-2|\Re(\lambda\Delta w)|}$. The variation formula proves the
remaining bound. Here $L=O(1/R)$.

An inward segment has growing sign $-\sigma_a$ and an outward one
has sign $\sigma_b$. Thus \eqref{eq:straight} and \eqref{eq:cross}
pair a row with the matching column at each cut, since
$\ell_\sigma r_\sigma=1$. Reversing a chart interchanges both
sign labels and contributes only a unit scalar. Start at an
ordinary point and end in the initial frame. The closing trace
makes the last matching pairing. The same argument on a regular
closed geodesic uses that its directed tangent returns to itself.
All normalized errors tend to zero for this fixed finite product.
The leading coefficient has modulus $\prod|\kappa|$, at least one.
Each radial piece has projection of the same sign as the adjacent
part of the same directed straight edge, so the total log modulus
of the removed exponentials is $RH_\gamma(\ee^{\ii\theta})$.
Subtracting two leaves the limit unchanged.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:faith}]
Proposition~\ref{prop:growth} gives a nonzero entire function for
each essential class on $Y$. Each zero set is discrete and the
group is countable by exhaustion by finitely punctured disks.
Peripheral powers are nonidentity unipotents by
Section~\ref{sec:transfer}. Taking the union of the exceptional
sets proves the assertions on $Y$.
The map $\pi$ is an unbranched covering on $X$ and injects
fundamental groups. A lifted conjugate of a power of a nonzero
meridian closes as the corresponding power on the reached sheet.
At zero the exponent must be divisible by four to close and the
lifted exponent is one fourth as large. Thus an essential class
remains essential after projection, proving the result upstairs.
\end{proof}

\begin{corollary}\label{cor:zeros}
The shortest length is $\ell=\frac12\int_0^\pi
H_\gamma(\ee^{\ii\theta})\,\dd\theta$. Let
$L_e=\{z:\Re(z\Delta w_e)=0\}$ with line measure $\dd l_e$.
Counting zeros $\xi$ of $\fall_\gamma$ with multiplicities $m_\xi$,
we have convergence against continuous compactly supported tests
\[
 \frac1R\sum_\xi m_\xi\delta_{\xi/R}
 \ \longrightarrow\ \frac1\pi\sum_e|\Delta w_e|\,\dd l_e .
\]
In particular the number in $|\lambda|\le R$ is
$2\ell R/\pi+o(R)$.
\end{corollary}
\begin{proof}
The angle integral follows by integrating the absolute cosine.
On fixed paths the state $(y,y'/\lambda)^{\mathsf T}$ has coefficient
$\lambda\left(\begin{smallmatrix}0&1\\q&0\end{smallmatrix}\right)$.
Thus $\log|\fall_\gamma(\lambda)|\le C(1+|\lambda|)$.
Divide out its finite order at zero to obtain $g$ with $g(0)\ne0$.
On each fixed disk $u_R(z)=R^{-1}\log|g(Rz)|$ for $R\ge1$ is
uniformly bounded above by a constant $C_0$ by the maximum principle.
Proposition~\ref{prop:growth} gives convergence to $H_\gamma$
along all but finitely many directions.

For clarity, set $v_R=C_0-u_R$. On each circle of radius $r$
its angular mean is bounded above by $v_R(0)$. For $0<a<1$
the Poisson average of the boundary values at $ar\ee^{\ii\theta}$
is bounded above by $v_R(ar\ee^{\ii\theta})$ by superharmonicity.
These Poisson averages are uniformly bounded for fixed $a$ by the
mean bound and the bounded kernel. Integrating their upper limit
therefore bounds the upper limit of the means by the mean of
$C_0-H_\gamma$ at radius $ar$. Let $a\uparrow1$ and use Fatou's
lemma for the reverse bound. Nonnegativity and convergence of the
means now give $L^1$ convergence on the circle. The uniform mean
bound gives local $L^1$ convergence by radial integration.
Applying the distributional Laplacian and using
$\Delta\log|z|=2\pi\delta_0$, $\Delta|\Re z|=2\,\dd l_{\ii\R}$
proves the limit, since the origin contributes only $O(1/R)$.
Positivity extends the convergence from smooth to continuous tests.
The unit circle has zero limiting mass.
\end{proof}

\section{Uniform estimates for finite lists}\label{sec:uniform}

\begin{lemma}\label{lem:directions}
For the fixed list on $Y$ the shortest representatives chosen
as in Lemma~\ref{lem:window} for words of length at most $n$
have $O(n^{2/3})$ different unoriented edge directions per word.
For each such word we can choose $\arg\lambda$ so that
\begin{equation}\label{eq:delta}
 |\Re(\lambda\Delta w_e)|\ge R\delta|\Delta w_e|\quad
 \text{for every edge},\qquad \delta=c n^{-2/3}.
\end{equation}
\end{lemma}
\begin{proof}
Choose fixed rectifiable representatives of the letters. The length
of a shortest representative is at most $Cn$. To bound short-edge
directions we place the compact region of Lemma~\ref{lem:window}
in a compact half-translation surface. Surround the region by a large
ordinary circle disjoint from the vertices. Cover that circle in a
regular annulus by the interiors of finitely many small closed
rectangles, horizontal and vertical in flat charts. The axes are
consistent up to reversal. Perturb the sides while preserving coverage
so that parallel sides do not coincide, no corner lies on another side
and no three sides meet. Transverse intersections are finite by
compactness. Fill bounded complementary components of the union
of the rectangles with the enclosed disk. Its outer boundary is
a simple rectilinear polygon, since each boundary point has a
half-disk or a single corner as local interior and the initial
circle is covered by interiors.

Double this polygonal region along the boundary using conjugate
charts on the other copy. Reflections across its horizontal and
vertical sides give transition derivatives $\pm1$ after conjugation,
and doubled corners have angles $\pi$ or $3\pi$. The cover on which
$\sqrt q\,\dd s$ in the original region becomes single valued,
obtained by taking the two choices of sign for the flat coordinates
and completing at the vertices, gives a compact translation surface.
Simple poles become regular marked points of this cover.
Take a further double cover branched at these points, adding one
regular point in the second copy if needed for even parity. Such a
cover is obtained by pairing branch points and gluing two cut
copies crosswise. This makes all the original vertices singular,
without creating extra singularities along any open edge under
consideration.

Each vertex-to-vertex straight edge lifts to a saddle connection
of the same length and direction up to sign. For this fixed surface
Masur's upper bound \cite[Theorem~5]{Eskin} gives $O(T^2)$ possible
directions of length at most $T\ge1$. Longer edges number at most
$Cn/T$. Taking $T=n^{1/3}$ proves the first assertion, including
the single direction of a regular closed geodesic. Each direction
excludes an angular set of measure $O(\delta)$ from
\eqref{eq:delta}. Choose $c$ sufficiently small.
\end{proof}

\begin{proposition}\label{prop:witness}
For the angle in \eqref{eq:delta} and $R=C_1 n^{2/3}$ with $C_1$
sufficiently large, one has $|\fall_v(\lambda)|>1$ for every
essential word under consideration, with the angle chosen per word.
\end{proposition}
\begin{proof}
Choose $r>0$ small enough for pairwise disjoint embedded cone disks
of radius $4r$ at the finitely many vertices in a compact enlargement
of the region from Lemma~\ref{lem:window}. Use the same cut radius
$r$ at every visit.

\smallskip
\noindent\emph{Near misses.}
Inside a cone chart a straight arc missing the vertex develops to
a straight line, whose distance from the vertex we denote by $h$.
If it enters radius $r$ with $h<r\delta/4$, replace the chord between
the radius-$r$ cuts by two radii and a turn at $|u|=1$ on the
same side of the vertex. Use the lift of the change of argument of
the original chord. This preserves its relative homotopy class,
including at a puncture. Each outward radius differs in direction
from the chord or its reverse by at most $\arcsin(\delta/4)$.
By \eqref{eq:delta} the radial projections have magnitude at least
$\delta/2$ per unit length after division by $R$, and their growth
signs match the incident straight portions. The two sector indices
differ by exactly one, since the opposite chord directions differ
by $\pi$ and the perturbations do not cross sector boundaries.
Equation~\eqref{eq:amp} then gives magnitude one. All genuine
visits satisfy the angle rules of Lemma~\ref{lem:polygon}.

\smallskip
\noindent\emph{Uniform block lengths.}
After leaving a cut a straight segment must reach radius $4r$
before it can return to the same cut circle. Other cut circles
have fixed positive separation. Uncut closed geodesics have a
positive lower length bound as well, since sufficiently short
ones in this compact region would lie in a regular or single
cone disk. Subdivide all remaining straight portions into lengths
between fixed positive constants, with upper bound less than $r$.
Along each resulting piece
\[
 \int|\{s,w\}|\,|\dd w|\le C/\delta .
\]
Indeed the Schwarzian is bounded outside the inner disks. A piece
entering one such disk is part of a single passage in the larger
disk. Unless cut, its line has $h\ge r\delta/4$, and
$\int_{\R}(h^2+x^2)^{-1}\,\dd x=\pi/h$ bounds the integral
up to a fixed factor by \eqref{eq:pert}.

\smallskip
\noindent\emph{Products.}
By \eqref{eq:straight} the normalized errors on straight blocks
are $O((R\delta)^{-1}+\exp(-c'R\delta))$ for $R\delta\ge1$.
For the cone blocks use \eqref{eq:cross} and
Lemma~\ref{lem:turns} after dividing by the coefficient
$\kappa$. Here $M\ge rR\delta/2$. There are finitely many orders
$p$ and their $\eta_p(R)$ tend to zero.
At every cut use the ordered basis consisting of the growing
and the opposite direction, with signs matched as in
Proposition~\ref{prop:growth}. Use exactly the initial basis on
return. The change of charts contributes unit phases and the
reversal of both labels when required. Thus after removing
one scalar of modulus at least $\exp(c''R\delta)$ per block,
each block is
\[
 \begin{pmatrix}1&0\\0&0\end{pmatrix}+E_j,\qquad
 \max_{a,b}|(E_j)_{ab}|\le 1/20
\]
for $C_1$ sufficiently large. For a detour the bound uses the
radial projections after replacement. No comparison of the two
exponential magnitudes before and after replacement is needed.

Each normalized block acts on vectors of slope of modulus at most
one, retaining at least $0.9$ of the original first-coordinate modulus
and taking the slope to modulus at most $1/9$. The composite slope map has a fixed point
by the fixed point theorem for the closed disk. Restoring the
scalars, the corresponding eigenvalue has modulus greater than
four if $0.9\exp(c''R\delta)>4$. The product has determinant one,
so its trace differs from two by more than one in modulus. This
argument is independent of the number of blocks.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:jets}]
For fixed paths representing the letters, the state in the proof
of Corollary~\ref{cor:zeros} yields
\[
 |f_v(2\pi\ii\lambda^2)|\le \exp(Cn(1+|\lambda|)).
\]
The inequality extends to zero by continuity. Put $t_v=2\pi\ii
\lambda_v^2$ for the witness in Proposition~\ref{prop:witness}.
Apply the maximum principle to $f_v(t)/t^m$ on $|t|\le2|t_v|$
with $m=\ord_0 f_v$. This gives
\[
 1<|f_v(t_v)|\le 2^{-m}\exp(C'n^{5/3}).
\]
For a list on $X$ use its projection to $Y$ and the peripheral
criterion in the proof of Theorem~\ref{th:faith}.

It remains to compare two classes, since trace alone is invariant
under conjugacy. For $t\ne0$ multiply the column in
\eqref{eq:system} by $\operatorname{diag}(t,1)$ and factor out
$I+uF$ on the left, now using $u=s-s_*$ with $s_*$ the base point.
The remaining equation is
\[
 \dd Z=t N(u)\frac{q(s)}{2\pi\ii}Z\,\dd s,\qquad
 N(u)=\begin{pmatrix}u&1\\-u^2&-u\end{pmatrix}.
\]
The trace identities extend to $t=0$. Use $M_v$ for transport
in this frame, $U=M_A$ and $V=M_B$. The linear coefficient for a
meridian about $\beta$ is $\rho_\beta N(\beta-s_*)$ by the
residue theorem, multiplied by four at the ramified origin for a
meridian upstairs. The leading nilpotents for $A,B$ have distinct
kernel lines. Consequently the following four matrices form a
holomorphic basis near zero.
\[
 I,\quad (U-I)/t,\quad (V-I)/t,\quad (V-I)(U-I)/t^2 .
\]
Indeed in the two kernel lines the limiting nilpotents are nonzero
multiples of $E$ and $F$, and the last matrix limits to a nonzero
multiple of $FE$.

If the four readings agree through degree $D\ge2$ for $v,w$,
trace pairing with this basis and its invertibility give
$M_v-M_w=O(t^{D-1})$. Thus $M_{vw^{-1}}=I+O(t^{D-1})$.
For an essential difference word the order bound just proved
applies directly. If the difference word is peripheral, append
one of $A,B$ about a different puncture. The resulting word is
essential by its two nonzero windings, and the appended meridian
has trace two, so the trace difference from two is still
$O(t^{D-1})$. Enlarge the original list by $A,B$ and use the
order bound with length $2n+1$. Choosing $D=\lceil C n^{5/3}\rceil$
with $C$ sufficiently large excludes both alternatives.
\end{proof}

\section*{Computational supplement}
Run \texttt{python3 anc/check.py} with Python 3.10 or later and
assertions enabled. The script checks Gaussian divisor counts,
the translated weights, four-matrix determinants and turn corrections
at simple poles. It also tests the cone amplitudes in floating-point
arithmetic. The recorded output is in \texttt{anc/check.txt}.
The proofs are independent of these finite checks.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on the complex geometry of integers. This paper addresses the single-parameter question left open in his earlier work on monodromy on the Gaussian lattice.

OpenAI's ChatGPT and Codex assisted with the mathematical derivations, proof checks, verification code and preparation of the English manuscript. AI tools generated most of the text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}